\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[margin=1.1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\numberwithin{equation}{section}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\Full}{\mathrm{Full}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Eind}{\mathrm{E}^{\mathrm{ind}}}
\newcommand{\Varind}{\operatorname{Var}^{\mathrm{ind}}}
\newcommand{\Pb}{\mathbf{P}}
\newcommand{\Eb}{\mathbf{E}}
\newcommand{\LV}{L^\infty_V}
\newcommand{\LVz}{L^\infty_{V,0}}
\newcommand{\sym}[1]{\mathtt{#1}}
\newcommand{\nmax}{n_{\max}}
\newcommand{\ress}{r_{\mathrm{ess}}}

\title[The width-branching operator on the real $3x+1$ map]{Spectral Theory of the Width-Branching Operator\\ on Konstadinidis's Real $3x+1$ Map}
\author{Omid Amiri}
\date{December 22, 2026}

\begin{document}

\begin{abstract}
Konstadinidis's real $3x+1$ map $U$ sends $x\ge 1$ to $x/2$ if $\lfloor x\rfloor$ is even and to $(3x+1)/2$ if $\lfloor x\rfloor$ is odd. Under iteration of $U$, a unit interval $[n,n+1)$ with $n$ a positive integer breaks up into pieces $[m,m+w)$ with integer left endpoints $m$ and widths $w\le 1$. Let $N_k(n)$ be the number of pieces after $k$ steps. We prove that the distribution of the widths, averaged over any $2^k$ consecutive integers $n$, is $\mathcal B^k\delta_1$, where $\mathcal B$ is an explicit linear operator on measures on $(0,1]$ (Theorem A). We then describe the spectrum of the dual operator $\mathcal B^*$ on a weighted space of functions. The Doob transform of $\mathcal B^*$ by its eigenfunction $w\mapsto w$ is a geometrically ergodic Markov kernel, and $1$ is an isolated point of the spectrum with a $2\times 2$ Jordan block (Theorem B). It follows that the average of $N_k$ over $2^k$ consecutive integers is $ck+O(1)$, where $c\approx 0.18393$ is the mass of the atom $\{1\}$ under the stationary law of the kernel. The essential spectral radius of $\mathcal B^*$ is $\rho(\alpha)=\frac14 2^\alpha+\frac34(2/3)^\alpha$, where $\alpha\in(0,1)$ is the exponent of the weight; its minimum $0.96591$ is the rate in Lagarias's bound for stopping times of the $3x+1$ map. The linear law holds for averages only. The variance of $N_k$ over $2^k$ consecutive integers grows exponentially in $k$ (Theorem C), because pieces that reach the same left endpoint see the same parities from then on. In the model in which the two parts of a split interval evolve independently, the variance grows like $k^3$. We also determine the largest interval to the right of an integer $n$ on which the parity sequence of $n$ persists, and give a short proof that the analogous maps with $3x+b$, $b\ge 1$ odd, have no periodic orbits other than integer ones.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The real \texorpdfstring{$3x+1$}{3x+1} map}

Let $T$ be the shortcut form of the $3x+1$ map on the positive integers,
\[
T(n)=\begin{cases} n/2, & n \text{ even},\\ (3n+1)/2, & n \text{ odd}.\end{cases}
\]
Konstadinidis \cite{Kon06} extended $T$ to the half-line $[1,\infty)$ by letting the parity of the integer part decide:
\begin{equation}\label{eq:U}
U(x)=\begin{cases} x/2, & \lfloor x\rfloor \text{ even},\\ (3x+1)/2, & \lfloor x\rfloor \text{ odd}.\end{cases}
\end{equation}
He proved that every periodic orbit of $U$ consists of integers \cite[Theorem~2.1]{Kon06}, so that $U$ has the same cycles as $T$, and he conjectured that every orbit of $U$ approaches the cycle $\{1,2\}$. The discontinuities of $U$ matter for the first statement: a continuous extension of $T$ to the real line always has a fixed point in $(1,2)$, because $T$ exchanges $1$ and $2$. The smooth and holomorphic extensions studied by Chamberland \cite{Cha96} and by Letherman, Schleicher and Wood \cite{LSW99} are of this kind.

Other real analogues have been studied recently. Inselmann \cite{Ins24} considers the map that multiplies $x$ by $1/2$ or $3/2$ according to the parity of the nearest integer, and shows that the lower limit of almost every orbit is below a fixed constant. Vasilyev \cite{Vas26} proves a version of Terras's theorem for a family of such multiplicative maps. His argument uses that the $t$-th iterate multiplies $x$ by one of $t+1$ constants; he points out that this fails for maps such as $n\mapsto(3n+1)/2$, whose iterates have a constant term depending on the whole parity sequence. The map $U$ has the same difficulty. Simons \cite[Section~8.2.1]{Sim08} notes that his method for excluding cycles does not carry over to $U$ either.

\subsection{Unit intervals under \texorpdfstring{$U$}{U}}

This paper is about the forward images of the unit intervals $[n,n+1)$, where $n$ is a positive integer. Consider an interval $[m,m+w)$ with an integer left endpoint $m\ge1$ and width $0<w\le1$. If $m$ is even, $U$ maps it onto $[m/2,m/2+w/2)$. If $m$ is odd, $U$ maps it onto $[h,h+3w/2)$ with $h=(3m+1)/2$. In both cases the image has an integer left endpoint. Its width is at most $1$ unless $m$ is odd and $w>2/3$. In that case the image contains the integer $h+1$, and we cut it there into $[h,h+1)$ and $[h+1,h+3w/2)$, of widths $1$ and $3w/2-1$.

Repeating this step $k$ times, we obtain from $[n,n+1)$ a finite collection $\cI_k(n)$ of intervals with integer left endpoints and widths in $(0,1]$. We call them the \emph{pieces} of generation $k$. Let $N_k(n)$ be the number of pieces, $\Full_k(n)$ the number of pieces of width $1$, and $W_k(n)$ the sum of their widths. The construction itself only gives $N_k(n)\le 2^k$.

\subsection{Results}

If the parities of the left endpoints were independent tosses of a fair coin, the mean distribution of the widths would evolve by a linear operator $\cB$ on measures on $(0,1]$ whose dual acts on functions by
\begin{equation}\label{eq:Bstar}
(\cB^*\phi)(w)=
\begin{cases}
\frac12\phi\bigl(\frac w2\bigr)+\frac12\phi\bigl(\frac{3w}2\bigr), & 0<w\le\frac23,\\[4pt]
\frac12\phi\bigl(\frac w2\bigr)+\frac12\bigl[\phi(1)+\phi\bigl(\frac{3w}2-1\bigr)\bigr], & \frac23<w\le1.
\end{cases}
\end{equation}
Models of the $3x+1$ map in which parities are replaced by coin tosses are common; see \cite{LW92}. For the widths of the pieces the model is exact on average. Theorem~\ref{thm:A} states that
\[
\frac1{2^k}\sum_{n=M}^{M+2^k-1}\ \sum_{I\in\cI_k(n)}\delta_{|I|}=\cB^k\delta_1
\qquad\text{for all } k\ge1,\ M\ge1.
\]
We call a set of $2^k$ consecutive positive integers a \emph{block}. The multiset of widths in generation $k$ depends only on $n$ modulo $2^k$, so every statistic of the widths has the same distribution in all blocks.

In Section~\ref{sec:B} we study $\cB^*$. It fixes the function $w\mapsto w$, because the children of a piece of width $w$ have total width $w/2$ or $3w/2$. The Doob transform $(Pg)(w)=w^{-1}\cB^*(wg)(w)$ is therefore a Markov kernel on $(0,1]$. It has an atom at $w=1$, and for $0<\alpha<1$ it satisfies a drift condition with the function $V(w)=w^{-\alpha}$. Theorem~\ref{thm:B} states that $P$ is geometrically ergodic, with a stationary law $\pi$ satisfying $c:=\pi(\{1\})>0$. On the space $X_\alpha$ of functions of the form $\phi(w)=a+O(w^{1-\alpha})$, the spectrum of $\cB^*$ consists of the point $1$, where $\cB^*$ has a $2\times2$ Jordan block, and a subset of a disc of radius $r<1$. The Jordan block produces linear growth of the block averages:
\begin{equation}\label{eq:introB}
\frac1{2^k}\sum_{n=M}^{M+2^k-1}N_k(n)=ck+c'+O(r^k),\qquad
\frac1{2^k}\sum_{n=M}^{M+2^k-1}\Full_k(n)=c+O(r^k),
\end{equation}
with a constant $c'$. The proof does not give an explicit value of $r$.

In Section~\ref{sec:renewal} we use the renewal structure of the chain at the atom. Let
\begin{equation}\label{eq:rho}
\rho(\alpha)=\tfrac14\,2^\alpha+\tfrac34\bigl(\tfrac23\bigr)^\alpha .
\end{equation}
The time $\tau$ of first return to $1$ satisfies $\Pb_1(\tau>n)\le\rho(\alpha)^n$ for every $\alpha\in(0,1)$, and $\rho(\alpha)$ is the essential spectral radius of $\cB^*$ on $X_\alpha$. Hence $r\ge\rho(\alpha)$ in Theorem~\ref{thm:B}. The minimum of $\rho$ is $2^{-\eta}\approx0.96591$, where $\eta\approx0.05004$ is the constant in Lagarias's bound $2^{-\eta k}$ for the density of the integers with stopping time greater than $k$ \cite[Theorem~D]{Lag85}. We also compute $c=0.1839266\pm0.0000004$; see \eqref{eq:cvalue}.

The law \eqref{eq:introB} concerns averages over blocks whose length depends on $k$. It does not describe a typical integer or a fixed one. In our computations the median of $N_k$ over a block is $3$ for $k=10,20,\dots,60$ and $4$ for $k=70,80,\dots,140$; see Section~\ref{sec:comp}. For a fixed $n$ the sequence $N_k(n)$ is nondecreasing; it can grow faster than linearly for a long time and then stop. For $n=27$ its values at $k=10,20,\dots,60$ are $13$, $17$, $38$, $68$, $121$, $205$, and $N_k(27)=480$ for all $k\ge89$: in generation $300$ every piece has the form $[1,1+w)$ with $w<2/3$ or $[2,2+w)$, and such pieces never split again.

The number of pieces is in fact far from concentrated around its mean. Theorem~\ref{thm:C} states that the variances of $N_k$ and $W_k$ over a block grow exponentially in $k$, at a rate of at least $1.029^k$. The reason is that the left endpoints of two pieces of the same interval can meet, and that the two pieces see the same parities from then on. For example, $8t+4$ and $8t+5$ both reach $3t+2$ after three steps. In the model in which the two children of a split evolve independently, the mean of $N_k$ is the same, but its variance is asymptotic to a multiple of $k^3$ (Proposition~\ref{prop:ind}). Exact computation shows that the variance of $N_k$ is smaller than in the independent model for $3\le k\le25$ and larger for $26\le k\le32$.

Section~\ref{sec:plateau} contains two results on single orbits. For an integer $n$ whose orbit reaches $1$, Theorem~\ref{thm:plateau} determines the largest $w$ such that all points of $[n,n+w)$ have the parity sequence of $n$, and compares it with $n/\nmax$, where $\nmax$ is the maximum of the orbit. Proposition~\ref{prop:cycles} gives a short proof that, for odd $b\ge1$, the analogue of $U$ with $3x+b$ in place of $3x+1$ has only integer periodic orbits on $(0,\infty)$. For $b=1$ this is Konstadinidis's theorem.

Theorem~\ref{thm:A} and parts of Theorem~\ref{thm:B} have been formalized in Lean~4. Section~\ref{sec:lean} says which parts, and describes the computations and the use of AI tools.

\section{Block averages}\label{sec:A}

\subsection{Pieces}

For an integer $n\ge1$ put $\cI_0(n)=\{[n,n+1)\}$, and let $\cI_{k+1}(n)$ be obtained from $\cI_k(n)$ by replacing every piece $[m,m+w)$ by its children. With $h=(3m+1)/2$, these are
\begin{equation}\label{eq:children}
\begin{aligned}
&\bigl[\tfrac m2,\tfrac m2+\tfrac w2\bigr) &&\text{if $m$ is even},\\
&\bigl[h,h+\tfrac{3w}2\bigr) &&\text{if $m$ is odd and $w\le\tfrac23$},\\
&[h,h+1)\ \text{ and }\ \bigl[h+1,h+\tfrac{3w}2\bigr) &&\text{if $m$ is odd and $w>\tfrac23$}.
\end{aligned}
\end{equation}
We treat $\cI_k(n)$ as a multiset, because different pieces can have the same left endpoint and can even coincide. The pieces of generation $k$ correspond to the maximal subintervals of $[n,n+1)$ on which the integers $\lfloor U^j(x)\rfloor$, $0\le j\le k$, are constant; a piece is the image of its subinterval under $U^k$. Pieces that have reached the neighbourhood $[1,5/3)$ of $1$, where $U^2(x)=(3x+1)/4$, are kept and not removed.

\begin{proposition}\label{prop:split}
For all $n\ge1$ and $k\ge1$ we have $N_k(n)-N_{k-1}(n)=\Full_k(n)$. Hence
\[
N_k(n)=1+\sum_{j=1}^k\Full_j(n).
\]
\end{proposition}

\begin{proof}
By induction, the width of a piece of generation $j$ has the form $a/2^j$ with an integer $1\le a\le2^j$. In particular it is never equal to $2/3$. An even step produces a child of width at most $1/2$, and an odd step from a piece of width $w<2/3$ produces a child of width $3w/2<1$. An odd step from a piece of width $w>2/3$ increases the number of pieces by one, and its children have widths $1$ and $3w/2-1\le1/2$. So the number of pieces of width $1$ in generation $k$ equals the number of splittings at step $k$, which is $N_k(n)-N_{k-1}(n)$.
\end{proof}

\subsection{Histories}

We label the children in \eqref{eq:children} by the symbols $\sym0$ ($m$ even), $\sym1$ ($m$ odd, no splitting), and $\sym{1L}$, $\sym{1R}$ (left and right child of a splitting). A word $\omega=(s_1,\dots,s_j)$ in these symbols determines widths $w_0(\omega)=1$, $w_1(\omega),\dots,w_j(\omega)$ by
\[
w_i=\tfrac12w_{i-1},\qquad \tfrac32w_{i-1},\qquad 1,\qquad \tfrac32w_{i-1}-1
\qquad\text{for } s_i=\sym0,\ \sym1,\ \sym{1L},\ \sym{1R}
\]
respectively. The word is \emph{admissible} if $w_{i-1}\le2/3$ whenever $s_i=\sym1$, and $w_{i-1}>2/3$ whenever $s_i\in\{\sym{1L},\sym{1R}\}$. Let $\Omega_j$ be the set of admissible words of length $j$, and for $\omega\in\Omega_j$ let $o(\omega)$ be the number of symbols of $\omega$ different from $\sym0$. The \emph{history} of a piece of generation $j$ is the word formed by the labels that lead to it. It belongs to $\Omega_j$, and different pieces of $\cI_j(n)$ have different histories.

The following lemma is the analogue for pieces of Terras's theorem \cite{Ter76} that the first $j$ parities of a $T$-orbit determine the starting integer modulo $2^j$, and conversely.

\begin{lemma}\label{lem:cong}
For every $j\ge0$ and every $\omega\in\Omega_j$ there are a residue class $r_\omega\in\ZZ/2^j\ZZ$ and an integer $C_\omega$ with the following properties.
\begin{enumerate}
\item The multiset $\cI_j(n)$ contains a piece with history $\omega$ if and only if $n\in r_\omega$.
\item For $n\in r_\omega$, the left endpoint of this piece is
\begin{equation}\label{eq:affine}
m_\omega(n)=\frac{3^{o(\omega)}\,n+C_\omega}{2^j}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For $j=0$ the only word is the empty one, with $r_\omega=\ZZ$ and $C_\omega=0$. Suppose that the lemma holds for $\omega\in\Omega_j$. For $n\in r_\omega$ we have $m_\omega(n+2^j)=m_\omega(n)+3^{o(\omega)}$, and $3^{o(\omega)}$ is odd. So $r_\omega$ is the union of two classes modulo $2^{j+1}$, one on which $m_\omega(n)$ is even and one on which it is odd. On the first class the piece has one child, with history $\omega\sym0$ and left endpoint $m_\omega(n)/2$. On the second class its children have the history $\omega\sym1$ if $w_j(\omega)\le2/3$, and the histories $\omega\sym{1L}$ and $\omega\sym{1R}$ if $w_j(\omega)>2/3$. Their left endpoints are $\frac12(3m_\omega(n)+1)$ for $\omega\sym1$ and $\omega\sym{1L}$, and $\frac12(3m_\omega(n)+1)+1$ for $\omega\sym{1R}$. Inserting \eqref{eq:affine} we obtain \eqref{eq:affine} for the children, with
\begin{equation}\label{eq:constants}
C_{\omega\sym0}=C_\omega,\qquad C_{\omega\sym1}=C_{\omega\sym{1L}}=3C_\omega+2^j,\qquad C_{\omega\sym{1R}}=3C_\omega+3\cdot2^j.\qedhere
\end{equation}
\end{proof}

The class $r_\omega$ can be the zero class, whose smallest positive element is $2^j$. Since $m_\omega(n)$ is an integer for $n\in r_\omega$, the class $r_\omega$ is determined by $j$, $o(\omega)$ and $C_\omega$: it is the set of solutions of $3^{o(\omega)}n\equiv-C_\omega\pmod{2^j}$.

\subsection{Theorem A}

For a finite complex Borel measure $\mu$ on $(0,1]$ let $\cB\mu$ be the measure with $\int\phi\,d(\cB\mu)=\int\cB^*\phi\,d\mu$ for all bounded Borel functions $\phi$. On point masses,
\begin{equation}\label{eq:B}
\cB\delta_w=\begin{cases}
\frac12\delta_{w/2}+\frac12\delta_{3w/2}, & 0<w\le\frac23,\\[3pt]
\frac12\delta_{w/2}+\frac12\bigl(\delta_1+\delta_{3w/2-1}\bigr), & \frac23<w\le1.
\end{cases}
\end{equation}

\begin{maintheorem}[Block averages]\label{thm:A}
Let $k\ge1$ and $M\ge1$ be integers.
\begin{enumerate}
\item The multiset of widths $\{|I|:I\in\cI_k(n)\}$ depends only on $n$ modulo $2^k$.
\item We have
\[
\frac1{2^k}\sum_{n=M}^{M+2^k-1}\ \sum_{I\in\cI_k(n)}\delta_{|I|}=\cB^k\delta_1 .
\]
Equivalently, for every bounded Borel function $\phi:(0,1]\to\CC$,
\begin{equation}\label{eq:Aphi}
\frac1{2^k}\sum_{n=M}^{M+2^k-1}\ \sum_{I\in\cI_k(n)}\phi(|I|)=\bigl((\cB^*)^k\phi\bigr)(1).
\end{equation}
\end{enumerate}
\end{maintheorem}

\begin{proof}
By Lemma~\ref{lem:cong}(1), a word $\omega\in\Omega_k$ contributes a piece of width $w_k(\omega)$ to $\cI_k(n)$ if and only if $n\in r_\omega$. This proves (1). For (2), let $0\le j\le k$. The block $M\le n<M+2^k$ contains $2^{k-j}$ elements of every residue class modulo $2^j$, so Lemma~\ref{lem:cong}(1) gives
\[
\mu_j:=\frac1{2^k}\sum_{n=M}^{M+2^k-1}\ \sum_{I\in\cI_j(n)}\delta_{|I|}=\sum_{\omega\in\Omega_j}2^{-j}\,\delta_{w_j(\omega)} .
\]
The words of $\Omega_{j+1}$ that extend $\omega\in\Omega_j$ are $\omega\sym0$ and $\omega\sym1$ if $w_j(\omega)\le2/3$, and $\omega\sym0$, $\omega\sym{1L}$ and $\omega\sym{1R}$ if $w_j(\omega)>2/3$. Comparing their widths with \eqref{eq:B} we get $\mu_{j+1}=\cB\mu_j$ for $0\le j<k$. Since $\mu_0=\delta_1$, this proves $\mu_k=\cB^k\delta_1$.
\end{proof}

If $X$ is a function of $n$ that depends only on $n$ modulo $2^k$ for some $k$, we write $\E[X]$ and $\Var(X)$ for its mean and variance over a block of length $2^k$. They do not depend on the choice of the block or of $k$. By Theorem~\ref{thm:A}(1) this applies to all functions of the widths. Taking $\phi=\one$, $\phi=\one_{\{1\}}$ and $\phi(w)=w$ in \eqref{eq:Aphi}, and using that $\cB^*$ fixes the function $w$ (see Section~\ref{sec:proofB}), we get
\begin{equation}\label{eq:means}
\E[N_k]=\bigl((\cB^*)^k\one\bigr)(1),\qquad \E[\Full_k]=\bigl((\cB^*)^k\one_{\{1\}}\bigr)(1),\qquad \E[W_k]=1 .
\end{equation}
Table~\ref{tab:first} lists the first values.

\begin{remark}\label{rem:siblings}
The two children of a split have consecutive left endpoints $h$ and $h+1$, so their next parities are opposite and not independent. This does not affect Theorem~\ref{thm:A}, because the sum over the pieces is linear and each history of length $j$ has density $2^{-j}$. It does affect second moments, which are studied in Section~\ref{sec:second}.
\end{remark}

\begin{table}[ht]
\centering
\caption{Means over a block and the variance of $N_k$. The means follow from \eqref{eq:means}; all entries were also obtained by enumerating the residue classes modulo $2^k$.}\label{tab:first}
\begin{tabular}{rrlrlr}
\toprule
$k$ & \multicolumn{2}{c}{$\E[N_k]$} & \multicolumn{2}{c}{$\E[\Full_k]$} & $\Var(N_k)$\\
\midrule
1 & $3/2$ & 1.500000 & $1/2$ & 0.500000 & 0.250000\\
2 & $7/4$ & 1.750000 & $1/4$ & 0.250000 & 0.687500\\
3 & $17/8$ & 2.125000 & $3/8$ & 0.375000 & 1.109375\\
4 & $39/16$ & 2.437500 & $5/16$ & 0.312500 & 1.996094\\
5 & $85/32$ & 2.656250 & $7/32$ & 0.218750 & 3.100586\\
6 & $187/64$ & 2.921875 & $17/64$ & 0.265625 & 4.197021\\
7 & $405/128$ & 3.164063 & $31/128$ & 0.242188 & 5.574646\\
8 & $859/256$ & 3.355469 & $49/256$ & 0.191406 & 7.119736\\
9 & $1829/512$ & 3.572266 & $111/512$ & 0.216797 & 8.733059\\
10 & $3871/1024$ & 3.780273 & $213/1024$ & 0.208008 & 10.614806\\
11 & $8173/2048$ & 3.990723 & $431/2048$ & 0.210449 & 12.637121\\
12 & $17223/4096$ & 4.204834 & $877/4096$ & 0.214111 & 14.883092\\
\bottomrule
\end{tabular}
\end{table}

\section{The spectrum of \texorpdfstring{$\cB^*$}{B*}}\label{sec:B}

\subsection{The function space}

On bounded functions with the supremum norm, $\cB^*$ has no spectral gap.

\begin{proposition}\label{prop:sup}
On the space of bounded Borel functions on $(0,1]$ with the supremum norm, the spectrum of $\cB^*$ is the closed unit disc.
\end{proposition}

\begin{proof}
The operator $\cB^*$ is positive, it fixes the function $w$, and $\cB^*\one=\one+\frac12\one_{(2/3,1]}\le1+\frac34w$. By induction $(\cB^*)^k\one\le1+\frac34kw$, so $\|(\cB^*)^k\|\le1+\frac34k$ and the spectral radius is at most $1$.

Conversely, let $|\lambda|\le1$. Choose real numbers $a,b$ with $\lambda=\frac12e^{ia}(1+e^{ib})$. For $J\ge1$ consider the points $x_{s,t}=2^{-2J-s}\,3^t$ with $0\le s,t\le J$. They are distinct, and $x_{s,t}\le1/4$ if $t<J$. Put
\[
\mu_J=\frac1{J^2}\sum_{0\le s,t<J}e^{-i(as+bt)}\,\delta_{x_{s,t}} ,
\]
a measure of total variation $1$. By \eqref{eq:B} we have $\cB\delta_{x_{s,t}}=\frac12\delta_{x_{s+1,t}}+\frac12\delta_{x_{s+1,t+1}}$ for $0\le s,t<J$. Hence for $1\le s,t<J$ the coefficient of $\delta_{x_{s,t}}$ in $\cB\mu_J$ is
\[
\frac1{2J^2}\bigl(e^{-i(a(s-1)+bt)}+e^{-i(a(s-1)+b(t-1))}\bigr)=\frac{\lambda}{J^2}\,e^{-i(as+bt)} ,
\]
so $\lambda\mu_J-\cB\mu_J$ is carried by the $4J$ points $x_{s,t}$ with $s\in\{0,J\}$ or $t\in\{0,J\}$. Its coefficients have modulus at most $2/J^2$, and its total variation is at most $8/J$. If $\lambda-\cB^*$ had a bounded inverse $R$, then for every Borel function $\phi$ with $|\phi|\le1$ we would have
\[
\Bigl|\int\phi\,d\mu_J\Bigr|=\Bigl|\int(\lambda-\cB^*)R\phi\,d\mu_J\Bigr|=\Bigl|\int R\phi\;d(\lambda\mu_J-\cB\mu_J)\Bigr|\le\frac{8\|R\|}J .
\]
Taking the supremum over $\phi$ gives $1\le8\|R\|/J$, which is false for large $J$.
\end{proof}

The proof uses only the behaviour of $\cB^*$ near $w=0$, and a spectral gap appears once the rate of convergence of $\phi(w)$ as $w\to0$ is controlled. Fix $\alpha\in(0,1)$ and put $V(w)=w^{-\alpha}$ for $0<w\le1$. Let $\LV$ be the Banach space of Borel functions $g:(0,1]\to\CC$ with
\[
\|g\|_V:=\sup_{0<w\le1}\frac{|g(w)|}{V(w)}=\sup_{0<w\le1}w^\alpha|g(w)|<\infty ,
\]
and define
\begin{equation}\label{eq:X}
X_\alpha=\CC\,\one\oplus w\LV=\{a+wg(w):a\in\CC,\ g\in\LV\},\qquad \|a+wg\|_{X_\alpha}=|a|+\|g\|_V .
\end{equation}

\begin{lemma}\label{lem:X}
The space $X_\alpha$ has the following properties.
\begin{enumerate}
\item The sum in \eqref{eq:X} is direct, and $X_\alpha$ is a Banach space.
\item A Borel function $\phi$ on $(0,1]$ belongs to $X_\alpha$ if and only if there are $a\in\CC$ and $K<\infty$ with $|\phi(w)-a|\le Kw^{1-\alpha}$ for all $w\in(0,1]$.
\item The functions $\one$, $w$ and $\one_{\{1\}}$ belong to $X_\alpha$. The functions $w^\beta$ with $0<\beta<1-\alpha$ and $w^{it}$ with $t\in\RR\setminus\{0\}$ do not.
\end{enumerate}
\end{lemma}

\begin{proof}
If $a+wg(w)=0$ for all $w$, then $|a|\le\|g\|_Vw^{1-\alpha}\to0$ as $w\to0$, so $a=0$ and $g=0$. Hence the sum is direct, and $X_\alpha$ is isometric to $\CC\oplus\LV$ with the norm $|a|+\|g\|_V$. Statement (2) is a reformulation of the definition, and (3) follows from (2).
\end{proof}

By \eqref{eq:means}, the functions in Lemma~\ref{lem:X}(3) that belong to $X_\alpha$ are those that count pieces, total width and full pieces.

\subsection{Theorem B}

Define
\begin{equation}\label{eq:Pdef}
(Pg)(w)=\frac1w\,\cB^*(wg)(w),
\end{equation}
where $wg$ denotes the function $w\mapsto wg(w)$, and
\begin{equation}\label{eq:q}
q(w)=\frac1{2w}\,\one_{(2/3,1]}(w).
\end{equation}
For a probability measure $\pi$ with $\int V\,d\pi<\infty$ we write $\pi(g)=\int g\,d\pi$ and $\LVz=\{u\in\LV:\pi(u)=0\}$.

\begin{maintheorem}[Spectrum of $\cB^*$ and growth of the block averages]\label{thm:B}
Let $0<\alpha<1$.
\begin{enumerate}
\item The operator $P$ is a Markov kernel on $(0,1]$ and is bounded on $\LV$. It has a unique invariant probability measure $\pi$, and
\[
\int V\,d\pi<\infty,\qquad c:=\pi(\{1\})>0 .
\]
There are constants $C<\infty$ and $r<1$ such that for all $g\in\LV$ and $k\ge0$
\begin{equation}\label{eq:gap}
\|P^kg-\pi(g)\|_V\le C\,r^k\,\|g\|_V .
\end{equation}
\item The space $X_\alpha$ is invariant under $\cB^*$, and $\cB^*$ is bounded on it. The series
\begin{equation}\label{eq:g}
g=\sum_{k=0}^\infty P^k(q-c)
\end{equation}
converges in $\LVz$. With $\phi_1(w)=w$ and $\psi(w)=1+wg(w)$ we have
\begin{equation}\label{eq:jordan}
\cB^*\phi_1=\phi_1,\qquad \cB^*\psi=\psi+c\,\phi_1,
\end{equation}
and $X_\alpha=\operatorname{span}\{\phi_1,\psi\}\oplus w\LVz$ is a decomposition into invariant subspaces. The spectrum of $\cB^*$ on $w\LVz$ is contained in $\{|\lambda|\le r\}$. In particular $1$ is an isolated point of the spectrum of $\cB^*$ on $X_\alpha$, and it is an eigenvalue with a single Jordan block, of size $2$.
\item For all $w\in(0,1]$ and $k\ge0$,
\begin{align}
\bigl((\cB^*)^k\one\bigr)(w)&=ckw+1+wg(w)-w(P^kg)(w),\label{eq:growthw}\\
\bigl((\cB^*)^k\one_{\{1\}}\bigr)(w)&=cw+O(w^{1-\alpha}r^k),\label{eq:fullw}
\end{align}
and $|w(P^kg)(w)|\le C\|g\|_Vw^{1-\alpha}r^k$. Consequently, for every block,
\begin{equation}\label{eq:growth}
\frac1{2^k}\sum_{n=M}^{M+2^k-1}N_k(n)=ck+1+g(1)+O(r^k),\qquad
\frac1{2^k}\sum_{n=M}^{M+2^k-1}\Full_k(n)=c+O(r^k).
\end{equation}
\end{enumerate}
\end{maintheorem}

The constants $C$ and $r$ come from Harris's theorem and are not explicit. The number $\rho(\alpha)$ in \eqref{eq:rho}, which appears in the drift condition below, is explicit, but it is not an upper bound for $r$. We show in Section~\ref{sec:ess} that $r\ge\rho(\alpha)$.

\subsection{Proof of Theorem B}\label{sec:proofB}
We show that $P$ is a Markov kernel, prove a drift condition for it, apply Harris's theorem, and translate the result back to $\cB^*$.

\subsubsection*{Step 1: the Markov kernel.}
By \eqref{eq:Bstar} we have $(\cB^*\phi_1)(w)=\frac w4+\frac{3w}4=w$ for $w\le2/3$ and $(\cB^*\phi_1)(w)=\frac w4+\frac12\bigl(1+\frac{3w}2-1\bigr)=w$ for $w>2/3$. So $\cB^*\phi_1=\phi_1$. Inserting \eqref{eq:Bstar} into \eqref{eq:Pdef} we get
\begin{equation}\label{eq:P}
(Pg)(w)=\begin{cases}
\frac14g\bigl(\frac w2\bigr)+\frac34g\bigl(\frac{3w}2\bigr), & 0<w\le\frac23,\\[4pt]
\frac14g\bigl(\frac w2\bigr)+\frac1{2w}\,g(1)+\frac u{2w}\,g(u),\quad u=\frac{3w}2-1, & \frac23<w\le1.
\end{cases}
\end{equation}
The coefficients are nonnegative, and they add up to $P\one=w^{-1}\cB^*\phi_1=1$. So $P$ is a Markov kernel. For $w\le2/3$ the logarithm of the state has the positive mean increment $\frac14\log\frac12+\frac34\log\frac32=\frac14\log\frac{27}{16}$, which drives the chain away from $0$.

\subsubsection*{Step 2: the drift condition.}
For $w\le2/3$, \eqref{eq:P} gives
\begin{equation}\label{eq:scaling}
(PV)(w)=\Bigl[\tfrac14\,2^\alpha+\tfrac34\bigl(\tfrac23\bigr)^\alpha\Bigr]w^{-\alpha}=\rho(\alpha)V(w).
\end{equation}
The function $\rho$ is strictly convex on $\RR$, and $\rho(0)=\rho(1)=1$. Hence $\rho(\alpha)<1$ for $0<\alpha<1$. For $w>2/3$ put $u=\frac{3w}2-1\in(0,\frac12]$. Then
\[
(PV)(w)=\tfrac14\bigl(\tfrac w2\bigr)^{-\alpha}+\tfrac1{2w}+\tfrac1{2w}\,u^{1-\alpha}\le K,\qquad
K=K(\alpha):=\tfrac14\,3^\alpha+\tfrac34+\tfrac34\,2^{\alpha-1}.
\]
Together,
\begin{equation}\label{eq:drift}
PV\le\rho(\alpha)V+K\one_{(2/3,1]}\le\rho(\alpha)V+K .
\end{equation}
Since $V\ge1$, this gives $|Pg|\le\|g\|_VPV\le(\rho(\alpha)+K)\|g\|_VV$, so $P$ is bounded on $\LV$ with norm at most $\rho(\alpha)+K$.

\begin{remark}\label{rem:lagarias}
The minimum of $\rho$ is attained at
\begin{equation}\label{eq:alphastar}
\alpha_*=\log_3\frac{3\log(3/2)}{\log2}\approx0.511923,\qquad \rho(\alpha_*)=2^{H(\log_32)-1}\approx0.965907,
\end{equation}
where $H(x)=-x\log_2x-(1-x)\log_2(1-x)$. Indeed, with $\alpha=1-\theta$ we have $\rho(\alpha)=\frac12\,2^{-\theta}(1+3^\theta)$, and at the minimum over $\theta$ the number $p=3^\theta/(1+3^\theta)$ equals $\log_32$; inserting $\theta=\log_3(p/(1-p))$ gives $\frac12p^{-p}(1-p)^{-(1-p)}$. The function $\frac12(2^{-\theta}+(3/2)^\theta)$ is the moment generating function of $\log(T(n)/n)$ when even and odd steps are equally likely and the summand $+1$ is neglected, and $1-H(\log_32)\approx0.05004$ is the constant in Lagarias's theorem \cite[Theorem~D]{Lag85} on the density of the integers with stopping time greater than $k$. At $\alpha=1/2$ the value $\rho(1/2)=(\sqrt2+\sqrt6)/4\approx0.965926$ is almost the same.
\end{remark}

\subsubsection*{Step 3: geometric ergodicity.}
Write $\rho=\rho(\alpha)$ and $K_\infty=K/(1-\rho)$. Iterating \eqref{eq:drift} we get, for all $n\ge1$,
\begin{equation}\label{eq:iterate}
P^nV\le\rho^nV+K\sum_{j=0}^{n-1}\rho^j\le\rho V+K_\infty .
\end{equation}
Fix a number $R>2K_\infty/(1-\rho)$, and then let $m\ge0$ be the smallest integer with $(3/2)^mR^{-1/\alpha}>2/3$. Put $Q=P^{m+1}$. We apply Harris's theorem, in the form given by Hairer and Mattingly \cite[Theorem~1.2]{HM11} (see also \cite[Chapter~15]{MT09}), to the kernel $Q$. It requires a drift condition and a minorization on the set $S_R=\{V\le R\}=[R^{-1/\alpha},1]$.

The drift condition is $QV\le\rho V+K_\infty$, which is \eqref{eq:iterate}, and $R>2K_\infty/(1-\rho)$ by the choice of $R$.

For the minorization let $w\in S_R$, and let $0\le j\le m$ be minimal with $(3/2)^jw>2/3$. By \eqref{eq:P}, the chain can move from $w$ to $(3/2)^jw$ in $j$ steps, each of probability $3/4$. It then jumps to $1$ with probability at least $1/2$, because $1/(2w')\ge1/2$ for $w'\in(2/3,1]$, and it stays at $1$ for the remaining $m-j$ steps with probability $1/2$ each. Hence
\[
Q(w,\{1\})\ge\bigl(\tfrac34\bigr)^j\cdot\tfrac12\cdot\bigl(\tfrac12\bigr)^{m-j}\ge2^{-(m+1)}\qquad\text{for all } w\in S_R .
\]

Harris's theorem now gives an invariant probability measure $\pi$ of $Q$ with $\int V\,d\pi<\infty$, unique among all probability measures, and constants $\tilde C<\infty$, $\tilde r<1$ with $\|Q^ng-\pi(g)\|_V\le\tilde C\,\tilde r^{\,n}\|g\|_V$ for all real-valued $g\in\LV$ and $n\ge0$; for complex-valued $g$ we apply this to the real and imaginary parts. (The norm in \cite{HM11} has the weight $1+V$ instead of $V$. Since $V\ge1$, the two norms are equivalent.) The measure $\pi P$ is also invariant under $Q$, so $\pi P=\pi$. Every $P$-invariant probability measure is $Q$-invariant, so $\pi$ is the only one. Writing $k=n(m+1)+\ell$ with $0\le\ell\le m$ and using $\|P^\ell\|\le(\rho+K)^m$, we obtain \eqref{eq:gap} with $r=\tilde r^{\,1/(m+1)}$.

Integrating \eqref{eq:iterate} with respect to $\pi$ gives $\int V\,d\pi\le K_\infty/(1-\rho)<R/2$. Hence $\pi(S_R)>1/2$ by Markov's inequality, and
\[
c=\pi(\{1\})\ge\int_{S_R}Q(w,\{1\})\,d\pi(w)>2^{-(m+2)}>0 .
\]
This proves part (1).

\subsubsection*{Step 4: the Jordan block.}
From \eqref{eq:Bstar} and \eqref{eq:q},
\begin{equation}\label{eq:oneq}
\cB^*\one=\one+\tfrac12\one_{(2/3,1]}=\one+wq .
\end{equation}
The function $q$ belongs to $\LV$, and $q(w)=P(w,\{1\})$ for all $w\ne2/3$. (At $w=2/3$ the chain moves to $1$ with probability $3/4$, whereas $q(2/3)=0$.) By \eqref{eq:gap} we have $\pi(A)=\lim_kP^k(1,A)$ for every Borel set $A$, and the measures $P^k(1,\cdot)$ are carried by the dyadic rationals. So $\pi(\{2/3\})=0$, and the invariance of $\pi$ gives
\begin{equation}\label{eq:piq}
\pi(q)=\int P(w,\{1\})\,d\pi(w)=\pi(\{1\})=c .
\end{equation}

For $a\in\CC$ and $f\in\LV$, \eqref{eq:oneq} and \eqref{eq:Pdef} give
\begin{equation}\label{eq:block}
\cB^*(a+wf)=a+w(aq+Pf).
\end{equation}
So $X_\alpha$ is invariant under $\cB^*$, and $\cB^*$ is bounded on $X_\alpha$. By \eqref{eq:gap}, $\LVz$ is invariant under $P$ and the spectral radius of $P$ on $\LVz$ is at most $r$. By \eqref{eq:piq}, $q-c\in\LVz$. Therefore the series \eqref{eq:g} converges in $\LVz$, and $g-Pg=q-c$. With \eqref{eq:block},
\[
\cB^*\psi=1+w(q+Pg)=1+w(g+c)=\psi+c\,\phi_1 .
\]
Every $a+wf\in X_\alpha$ can be written in a unique way as
\[
a+wf=a\psi+\pi(f)\phi_1+w\bigl(f-ag-\pi(f)\bigr)
\]
with $f-ag-\pi(f)\in\LVz$, since $\pi(g)=0$. This gives the decomposition of $X_\alpha$. The subspace $\operatorname{span}\{\phi_1,\psi\}$ is invariant, and $\cB^*$ acts on it by the matrix $\bigl(\begin{smallmatrix}1&c\\0&1\end{smallmatrix}\bigr)$ with $c>0$. On $w\LVz$ the operator $\cB^*$ is conjugate to $P$ on $\LVz$ by the isometry $u\mapsto wu$. This proves part (2).

Finally $\one=\psi-wg$ and $(\cB^*)^k\psi=\psi+kc\,\phi_1$, which gives \eqref{eq:growthw}. The estimate for $w(P^kg)(w)$ is \eqref{eq:gap} with $\pi(g)=0$. Since $\one_{\{1\}}=w\one_{\{1\}}$, we have $(\cB^*)^k\one_{\{1\}}=w\,P^k\one_{\{1\}}$, and \eqref{eq:fullw} follows from \eqref{eq:gap}. The formulas \eqref{eq:growth} are the case $w=1$, by \eqref{eq:Aphi}. This completes the proof of Theorem~\ref{thm:B}.\qed

\section{Return times and the size of the spectral gap}\label{sec:renewal}

\subsection{The return time to \texorpdfstring{$1$}{1}}

Let $(Y_k)_{k\ge0}$ be the Markov chain on $(0,1]$ with kernel $P$, and write $\Pb_w$ and $\Eb_w$ for probabilities and expectations when $Y_0=w$. By \eqref{eq:P}, the chain moves from $w$ to each of the two or three possible children of a piece of width $w$ with probability equal to the width of the child divided by $2w$. So the chain started at $1$ follows a given history $\omega\in\Omega_k$ with probability
\begin{equation}\label{eq:pathprob}
\prod_{i=1}^k\frac{w_i(\omega)}{2w_{i-1}(\omega)}=2^{-k}w_k(\omega).
\end{equation}
From $w=1$ the symbols $\sym0$ and $\sym{1R}$ both lead to the width $1/2$, each with probability $1/4$. The widths alone do not distinguish them, so in statements about histories we let the chain record the symbol chosen at each step.

Let
\[
\tau=\min\{k\ge1:Y_k=1\},\qquad f_k=\Pb_1(\tau=k),\qquad p_k=\Pb_1(Y_k=1),\qquad F(z)=\sum_{k\ge1}f_kz^k .
\]
Since $(\cB^*)^k\one_{\{1\}}=wP^k\one_{\{1\}}$, we have $p_k=\E[\Full_k]$ by \eqref{eq:means}. A decomposition at the first return and Proposition~\ref{prop:split} give
\begin{equation}\label{eq:renewal}
p_k=\sum_{j=1}^kf_jp_{k-j}\quad(k\ge1),\qquad
\sum_{k\ge0}p_kz^k=\frac1{1-F(z)}\quad(|z|<1),\qquad
\E[N_k]=1+\sum_{j=1}^kp_j .
\end{equation}

\begin{lemma}\label{lem:tail}
For all $0<\alpha<1$ and $n\ge0$ we have $\Pb_1(\tau>n)\le\rho(\alpha)^n$. In particular $\Eb_1[\tau]\le(1-\rho(\alpha_*))^{-1}<29.4$.
\end{lemma}

\begin{proof}
Write $\rho=\rho(\alpha)$ and define an operator $\widehat P$ by $(\widehat Ph)(w)=(Ph)(w)-q(w)h(1)$. By \eqref{eq:P} and \eqref{eq:q},
\[
(\widehat Ph)(w)=(Ph)(w)\quad\bigl(w\le\tfrac23\bigr),\qquad
(\widehat Ph)(w)=\tfrac14h\bigl(\tfrac w2\bigr)+\tfrac u{2w}\,h(u),\quad u=\tfrac{3w}2-1\quad\bigl(w>\tfrac23\bigr).
\]
So $\widehat P$ is a positive operator, and $(\widehat Ph)(w)$ is the expectation of $h(Y_1)\one_{\{Y_1\ne1\}}$ under $\Pb_w$ unless $w=2/3$. The chain started at $1$ visits only dyadic rationals and hence never visits $2/3$. Therefore $\Pb_1(\tau>n)=(\widehat P^n\one)(1)$.

Put $\beta=2^{\alpha-1}/\rho$. Since $\rho=\frac14\,2^\alpha(1+3^{1-\alpha})\ge\frac12\,2^\alpha$, we have $\beta\le1$. Let $V_\beta=V$ on $(0,\frac23]$ and $V_\beta=\beta V$ on $(\frac23,1]$. We claim that
\begin{equation}\label{eq:tabooV}
\widehat PV_\beta\le\rho V_\beta .
\end{equation}
If $w\le2/3$, then $(\widehat PV_\beta)(w)\le(PV)(w)=\rho V(w)=\rho V_\beta(w)$ by \eqref{eq:scaling}. If $w>2/3$, then $\frac w2$ and $u=\frac{3w}2-1$ are at most $\frac12$, and $u\le\frac w2$ because $w\le1$. Hence
\[
(\widehat PV_\beta)(w)=\tfrac14\bigl(\tfrac w2\bigr)^{-\alpha}+\tfrac1{2w}\,u^{1-\alpha}
\le\tfrac14\bigl(\tfrac w2\bigr)^{-\alpha}+\tfrac1{2w}\bigl(\tfrac w2\bigr)^{1-\alpha}
=\tfrac12\bigl(\tfrac w2\bigr)^{-\alpha}=2^{\alpha-1}w^{-\alpha}=\rho V_\beta(w).
\]
This proves \eqref{eq:tabooV}, and so $\widehat P^nV_\beta\le\rho^nV_\beta$ for all $n\ge0$. Since $V_\beta\ge\beta$ on $(0,1]$ and $V_\beta(1)=\beta$, we get $(\widehat P^n\one)(1)\le\beta^{-1}(\widehat P^nV_\beta)(1)\le\rho^n$. The bound for $\Eb_1[\tau]=\sum_{n\ge0}\Pb_1(\tau>n)$ follows with $\alpha=\alpha_*$ and \eqref{eq:alphastar}.
\end{proof}

Since $\beta V\le V_\beta\le V$, the proof also shows that
\begin{equation}\label{eq:taboonorm}
\|\widehat P^n\|\le\beta^{-1}\rho(\alpha)^n\qquad\text{on }\LV\text{ for all }n\ge0 .
\end{equation}

\begin{proposition}\label{prop:F}
The power series $F$ converges for $|z|<1/\rho(\alpha_*)\approx1.0353$. We have $F(1)=1$, and $|F(z)|<1$ for all $z\ne1$ with $|z|\le1$. Moreover
\[
F'(1)=\Eb_1[\tau]=\frac1c ,
\]
so $c>0.034$, and the only pole of $1/(1-F)$ in the closed unit disc is a simple pole at $z=1$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:tail}, $f_{n+1}\le\Pb_1(\tau>n)\le\rho(\alpha_*)^n$ and $\tau$ is finite almost surely. This gives the convergence and $F(1)=1$. For $|z|<1$ we have $|F(z)|\le F(|z|)<1$. The paths $1,1$ and $1,\frac12,\frac34,1$ show that $f_1=\frac12$ and $f_3\ge\frac12\cdot\frac34\cdot\frac23=\frac14$, and the path $1,\frac12,\frac14,\frac38,\frac9{16},\frac{27}{32},1$ shows that $f_6>0$. If $|z|=1$ and $|F(z)|=1=\sum f_k$, then the numbers $z^k$ with $f_k>0$ are all equal. Hence $z=z^3=z^6$, so $z^2=z^5=1$ and $z=1$.

By \eqref{eq:fullw} with $w=1$ we have $p_k\to c$. So $(1-x)\sum_kp_kx^k\to c$ as $x\uparrow1$, whereas $(1-x)/(1-F(x))\to1/F'(1)$. This proves $F'(1)=1/c$, which is Kac's formula for the atom $\{1\}$, and Lemma~\ref{lem:tail} gives $c\ge1-\rho(\alpha_*)>0.034$. Since $F'(1)\ne0$, the pole at $1$ is simple.
\end{proof}

\subsection{The essential spectral radius}\label{sec:ess}

The essential spectral radius $\ress(A)$ of a bounded operator $A$ on a Banach space is the smallest number $R\ge0$ such that $\lambda-A$ is a Fredholm operator whenever $|\lambda|>R$; see \cite{Nus70}. It is at most the spectral radius of $A$, it does not change if a compact operator is added to $A$, and every point of the spectrum of $A$ with $|\lambda|>\ress(A)$ is an isolated eigenvalue of finite algebraic multiplicity.

\begin{proposition}\label{prop:ess}
Let $0<\alpha<1$.
\begin{enumerate}
\item The essential spectral radius of $P$ on $\LV$ is $\rho(\alpha)$, and so is that of $\cB^*$ on $X_\alpha$.
\item The operators $P$ on $\LV$ and $\cB^*$ on $X_\alpha$ have the same spectrum. A number $\lambda$ with $|\lambda|>\rho(\alpha)$ belongs to it if and only if $F(1/\lambda)=1$.
\item Every number $r$ for which \eqref{eq:gap} holds satisfies $r\ge\rho(\alpha)$. The infimum of all such $r$ is the larger of $\rho(\alpha)$ and the supremum of $|\lambda|$ over the solutions $\lambda\ne1$ of $F(1/\lambda)=1$ with $|\lambda|>\rho(\alpha)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\delta_1$ be the functional $h\mapsto h(1)$, which is bounded on $\LV$. With the operator $\widehat P$ of Lemma~\ref{lem:tail} we have
\[
P=\widehat P+q\otimes\delta_1,\qquad (q\otimes\delta_1)h=h(1)\,q ,
\]
so $P$ differs from $\widehat P$ by an operator of rank one. By \eqref{eq:taboonorm} the spectral radius of $\widehat P$ is at most $\rho(\alpha)$. Hence $\ress(P)=\ress(\widehat P)\le\rho(\alpha)$. If $|\lambda|>\rho(\alpha)$, put $u_\lambda=(\lambda-\widehat P)^{-1}q=\sum_{n\ge0}\lambda^{-n-1}\widehat P^nq$. Then
\[
\lambda-P=(\lambda-\widehat P)\bigl(I-u_\lambda\otimes\delta_1\bigr),\qquad
u_\lambda(1)=\sum_{n\ge0}\lambda^{-n-1}f_{n+1}=F(1/\lambda),
\]
because $(\widehat P^nq)(1)=\Pb_1(\tau=n+1)$. The operator $I-u_\lambda\otimes\delta_1$ is invertible if $u_\lambda(1)\ne1$, and it has the kernel $\CC u_\lambda$ if $u_\lambda(1)=1$. This proves (2) for $P$.

By \eqref{eq:block}, $\cB^*$ is block triangular with respect to $X_\alpha=\CC\one\oplus w\LV$, and its diagonal blocks are the number $1$ and an operator conjugate to $P$ on $\LV$. So for $\lambda\ne1$ the operator $\lambda-\cB^*$ is invertible on $X_\alpha$ if and only if $\lambda-P$ is invertible on $\LV$. The number $1$ belongs to both spectra. Since the off-diagonal block has rank one, the essential spectral radii are also equal. This proves (2), and it remains to show that $\ress(P)\ge\rho(\alpha)$.

For $n\ge2$ let $\chi_n(s)=\max\bigl(0,1-|s-n^2-n|/n\bigr)$ for $s\in\RR$. This function has the Lipschitz constant $1/n$, the maximum $1$, and the support $[n^2,n^2+2n]$. Put
\[
g_n(w)=w^{-\alpha}\chi_n(-\log w).
\]
The supports of the functions $g_n$ are disjoint and $\|g_n\|_V=1$, so $\|g_n-g_{n'}\|_V=1$ for $n\ne n'$, and no subsequence converges. We show that $\|Pg_n-\rho(\alpha)g_n\|_V\to0$. For $w\le\frac23$ and $s=-\log w$, \eqref{eq:P} gives
\[
w^\alpha\bigl(Pg_n-\rho(\alpha)g_n\bigr)(w)=\tfrac14\,2^\alpha\bigl[\chi_n(s+\log2)-\chi_n(s)\bigr]+\tfrac34\bigl(\tfrac23\bigr)^\alpha\bigl[\chi_n(s-\log\tfrac32)-\chi_n(s)\bigr],
\]
which is at most $\rho(\alpha)(\log2)/n$ in absolute value. For $w>\frac23$ the numbers $w$, $1$ and $\frac w2$ are greater than $\frac13>e^{-4}$, so $g_n$ vanishes there, and with $u=\frac{3w}2-1$ we have
\[
w^\alpha\bigl|\bigl(Pg_n-\rho(\alpha)g_n\bigr)(w)\bigr|=\frac{w^\alpha u}{2w}\,g_n(u)\le\tfrac34\,u^{1-\alpha}\chi_n(-\log u)\le\tfrac34\,e^{-(1-\alpha)n^2} .
\]
Both bounds tend to $0$. If $\rho(\alpha)-P$ were a Fredholm operator, then a bounded sequence $(g_n)$ with $(\rho(\alpha)-P)g_n\to0$ would have a convergent subsequence. So it is not, and $\ress(P)\ge\rho(\alpha)$. This proves (1).

For (3), let $P_0$ be the restriction of $P$ to $\LVz$. The infimum of the admissible $r$ is the spectral radius of $P_0$: on the one hand \eqref{eq:gap} gives $\|P_0^k\|\le Cr^k$, and on the other hand $P^kh-\pi(h)=P_0^k(h-\pi(h))$ for $h\in\LV$. Since $\LV=\CC\one\oplus\LVz$ and $P\one=\one$, the spectrum of $P$ is the union of $\{1\}$ and the spectrum of $P_0$, which does not contain $1$, and $\ress(P_0)=\ress(P)=\rho(\alpha)$. So the spectral radius of $P_0$ is at least $\rho(\alpha)$, and (3) follows from (2).
\end{proof}

For the exponent $\alpha_*$ of Remark~\ref{rem:lagarias} the proposition gives $r\ge0.9659$. We do not know whether $F(1/\lambda)=1$ has solutions $\lambda\ne1$ with $|\lambda|>\rho(\alpha)$. The numerical evidence is against it. We have $(1-F(z))/(1-z)=\sum_{n\ge0}\Pb_1(\tau>n)z^n$. With double-precision approximations of the coefficients for $n\le260$ and an estimate for the remaining ones, the winding number of this function around $0$ on the circle $|z|=1.03$ is $0$, which would exclude solutions with $|\lambda|>1/1.03\approx0.971$.

\subsection{The numerical value of \texorpdfstring{$c$}{c}}\label{sec:numc}

By \eqref{eq:pathprob}, $2^kf_k$ is the number of histories of length $k$ from $1$ that return to the width $1$ for the first time at step $k$. An enumeration gives
\begin{gather*}
f_1=\tfrac12,\quad f_3=\tfrac14,\quad f_6=\tfrac1{16},\quad f_9=\tfrac1{32},\quad f_{10}=\tfrac1{256},\quad f_{11}=\tfrac9{256},\\
f_{12}=\tfrac1{128},\quad f_{13}=\tfrac1{2048},\quad f_{14}=\tfrac{41}{2048},
\end{gather*}
and $f_k=0$ for $k=2,4,5,7,8$. The tail of $\tau$ is long. For example, $\Pb_1(\tau>41)\approx0.0153$, and the event $\tau>41$ contributes $0.943$ to $\Eb_1[\tau]$. For this reason $p_k=\E[\Full_k]$ approaches $c$ slowly: we have $p_{10}\approx0.2080$, $p_{20}\approx0.1972$, $p_{40}\approx0.1864$, $p_{60}\approx0.1848$, $p_{80}\approx0.1842$ and $p_{100}\approx0.1840$.

We computed $f_k$ and $\Pb_1(\tau>k)$ exactly for $k\le56$, together with the distribution of $Y_{56}$ on the event $\tau>56$, which has probability $0.00728$. Only the contribution of this event was simulated, with $8\cdot10^8$ samples. The result, with margins of $1.96$ standard errors, is
\begin{equation}\label{eq:cvalue}
\Eb_1[\tau]=5.436952\pm0.000011,\qquad c=0.1839266\pm0.0000004 .
\end{equation}
For every Borel set $A$ the number $\pi(A)$ is $c$ times the mean number of visits to $A$ before the time $\tau$. From the same computation we obtain
\begin{equation}\label{eq:pivalues}
\pi\bigl((\tfrac23,1]\bigr)=0.3279874\pm0.0000007,\qquad \int w\,d\pi(w)=0.4965117\pm0.0000009 .
\end{equation}
Proposition~\ref{prop:ind}(1) below states that $\frac32\pi((\frac23,1])-2c=\frac14\int w\,d\pi(w)$, which provides a check. The computed values of the two sides are $0.1241280$ and $0.1241279$; their difference is $(0.5\pm0.9)\cdot10^{-7}$.

\section{Parity plateaus and periodic orbits}\label{sec:plateau}

\subsection{How far the parity sequence of an integer persists}

For an integer $n\ge1$ let $n_t=T^t(n)$, let $o_t$ be the number of odd integers among $n_0,\dots,n_{t-1}$, and let $S_t=3^{o_t}/2^t$, so that $S_0=1$. Let $w_\infty(n)$ be the supremum of the numbers $w\in[0,1]$ such that for every $x\in[n,n+w)$ and every $t\ge0$ the integers $\lfloor U^t(x)\rfloor$ and $n_t$ have the same parity. If the orbit of $n$ reaches $1$, put
\[
\sigma_\infty(n)=\min\{t\ge0:n_t=1\},\qquad \nmax=\max_{t\ge0}n_t,\qquad
\kappa(n)=\prod_{\substack{0\le t<\sigma_\infty(n)\\ n_t\text{ odd}}}\Bigl(1+\frac1{3n_t}\Bigr)^{-1}\in(0,1].
\]

\begin{theorem}\label{thm:plateau}
Let $n\ge1$ be an integer whose $T$-orbit reaches $1$.
\begin{enumerate}
\item The set of all $x\in[n,n+1)$ such that $\lfloor U^t(x)\rfloor\equiv n_t\pmod2$ for all $t\ge0$ is the interval $[n,n+w_\infty(n))$. We have $w_\infty(1)=\frac23$ and
\begin{equation}\label{eq:winf}
w_\infty(n)=\min_{0\le t<\sigma_\infty(n)}\frac{2^t}{3^{o_t}}\qquad\text{for } n\ge2 .
\end{equation}
\item For $n\ge2$,
\begin{equation}\label{eq:sandwich}
\frac n{\nmax}\le w_\infty(n)\le\frac1{\kappa(n)}\cdot\frac n{\nmax} .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Let $x=n+f$ with $0\le f<1$. As long as $\lfloor U^j(x)\rfloor=n_j$ for all $j<t$, induction gives $U^t(x)=n_t+S_tf$. If $S_tf<1$ for all $t$, then $\lfloor U^t(x)\rfloor=n_t$ for all $t$, and $x$ has the parity sequence of $n$. Otherwise let $t\ge1$ be the first index with $S_tf\ge1$. Since $S_t\le\frac32S_{t-1}$, we have $1\le S_tf<\frac32$. So $\lfloor U^t(x)\rfloor=n_t+1$, which does not have the parity of $n_t$. Hence $x$ has the parity sequence of $n$ if and only if $f<1/S_t$ for all $t\ge0$.

If $n=1$, then $S_{2m}=(3/4)^m$ and $S_{2m+1}=\frac32(3/4)^m$, so the maximum of $S_t$ is $S_1=\frac32$ and $w_\infty(1)=\frac23$. Let $n\ge2$ and $\sigma=\sigma_\infty(n)$. The only positive integer $m$ with $T(m)=1$ is $m=2$, so $n_{\sigma-1}=2$ and $S_{\sigma-1}=2S_\sigma$. For $m\ge0$ we have $S_{\sigma+m}\le\frac32S_\sigma<S_{\sigma-1}$ by the case $n=1$. So the maximum of $S_t$ over all $t\ge0$ is attained at some $t<\sigma$. This proves (1).

An odd step gives $n_{t+1}=\frac32n_t\bigl(1+\frac1{3n_t}\bigr)$ and an even step gives $n_{t+1}=\frac12n_t$. Therefore
\begin{equation}\label{eq:product}
n_t=n\,S_t\prod_{\substack{0\le j<t\\ n_j\text{ odd}}}\Bigl(1+\frac1{3n_j}\Bigr).
\end{equation}
All factors of the product are greater than $1$, so $nS_t\le n_t\le\nmax$ and $1/S_t\ge n/\nmax$ for all $t$. This is the lower bound in \eqref{eq:sandwich}. For the upper bound choose $t<\sigma$ with $n_t=\nmax$. For this $t$ the product in \eqref{eq:product} is at most $1/\kappa(n)$. Hence $\nmax\le nS_t/\kappa(n)$, and $w_\infty(n)\le1/S_t\le\kappa(n)^{-1}n/\nmax$.
\end{proof}

By \eqref{eq:product} with $t=\sigma_\infty(n)$ we have $1/\kappa(n)=2^t/(3^{o_t}n)$. Nikzad, Frinkle and Bagherzadeh \cite{NFB26} bound this number by $4/3$ for every $n$ whose orbit reaches $1$; with their result, \eqref{eq:sandwich} becomes
\[
\frac n{\nmax}\le w_\infty(n)<\frac43\cdot\frac n{\nmax} .
\]
For $2\le n<10^7$ the minimum of $\kappa(n)$ is $0.79799\dots$, attained at $n=993$. As an example, for $n=27$ we have $\nmax=4616$, and $w_\infty(27)=0.006329$ by \eqref{eq:winf}. The bounds in \eqref{eq:sandwich} are $0.005849$ and $0.007012$.

\subsection{Periodic orbits}

For an odd integer $b$ and $x>0$ let $U_b(x)=x/2$ if $\lfloor x\rfloor$ is even and $U_b(x)=(3x+b)/2$ if $\lfloor x\rfloor$ is odd. For $b=1$ the following statement is due to Konstadinidis \cite[Theorem~2.1]{Kon06}.

\begin{proposition}\label{prop:cycles}
If $b\ge1$ is odd, then every periodic orbit of $U_b$ in $(0,\infty)$ consists of integers.
\end{proposition}

\begin{proof}
Let $U_b^k(x_0)=x_0$ with $k\ge1$ and $x_0>0$. Write $x_t=U_b^t(x_0)=m_t+f_t$ with $m_t=\lfloor x_t\rfloor$ and $0\le f_t<1$, and let $o$ be the number of indices $0\le t<k$ for which $m_t$ is odd. Then $o\ge1$, since otherwise $x_k=2^{-k}x_0<x_0$. Multiplying the quotients $x_{t+1}/x_t$ around the orbit we get
\begin{equation}\label{eq:cycleproduct}
1=\prod_{t=0}^{k-1}\frac{x_{t+1}}{x_t}=\frac{3^o}{2^k}\prod_{\substack{0\le t<k\\ m_t\text{ odd}}}\Bigl(1+\frac b{3x_t}\Bigr)>\frac{3^o}{2^k} .
\end{equation}
If $m_t$ is even, then $m_t/2$ is an integer and $f_{t+1}=\frac12f_t$. If $m_t$ is odd, then $(3m_t+b)/2$ is an integer, and $f_{t+1}$ is the fractional part of $\frac32f_t$, so that $f_{t+1}\le\frac32f_t$. After $k$ steps we obtain $f_0=f_k\le\frac{3^o}{2^k}f_0$. By \eqref{eq:cycleproduct} this forces $f_0=0$. So $x_0$ is an integer, and the same argument applies to every point of the orbit.
\end{proof}

The assumption $b>0$ cannot be dropped. For $b=-1$ the factors in \eqref{eq:cycleproduct} are less than $1$ and $3^o/2^k>1$, so nothing prevents fractional parts from surviving. A search through all parity patterns shows that $U_{-1}$ has $87$ periodic orbits of period at most $22$ in $(0,\infty)$. Three of them consist of integers, namely those of $1$, $5$ and $17$, and the other $84$ do not contain any integer. The shortest of these has period $6$ and contains $211/179$.

\begin{remark}\label{rem:complex}
Pe \cite{Pe04} studied a map of the complex plane that uses the parity of $\lceil|z|\rceil$. If $\lfloor x\rfloor$ is replaced by $\lfloor|z|\rfloor$, then \eqref{eq:U} also defines a map of $\CC$. All its periodic points are real: if $z$ has period $k$ and its orbit contains $o$ odd steps, then $(2^k-3^o)z$ is an integer. On the negative real axis the map is conjugate to $U_{-1}$ by $x\mapsto-x$, so it has periodic points that are not integers. We do not know an analogue of Theorem~\ref{thm:A} for this map, because the parity of $\lfloor|z|\rfloor$ is not determined by congruences.
\end{remark}

\section{Second moments}\label{sec:second}

\subsection{Independent children}\label{sec:ind}

Consider the branching process that starts with one particle of width $w\in(0,1]$ and in which every particle is replaced at each step, independently of all others, as in \eqref{eq:B}: with probability $\frac12$ by one child of width $w/2$, and with probability $\frac12$ by one child of width $3w/2$ if $w\le2/3$, or by two children of widths $1$ and $3w/2-1$ if $w>2/3$. We call this the \emph{independent model}. We write again $N_k$ and $W_k$ for the number of particles and their total width after $k$ steps, and $\Eind_w$, $\Varind_w$ for expectations and variances. Then
\[
\Eind_w[N_k]=\bigl((\cB^*)^k\one\bigr)(w),\qquad \Eind_w[W_k]=w ,
\]
which for $w=1$ are the block averages in \eqref{eq:means}.

\begin{proposition}\label{prop:ind}
Let $\pi$ and $c$ be as in Theorem~\ref{thm:B}, and let
\[
\gamma=\int h_0\,d\pi,\qquad h_0(w)=\Bigl(\frac32-\frac1w\Bigr)\one_{(2/3,1]}(w).
\]
\begin{enumerate}
\item We have $\gamma=\frac32\pi((\frac23,1])-2c=\frac14\int w\,d\pi(w)$ and $\gamma\ge\frac c2>0$.
\item As $k\to\infty$, uniformly in $w\in(0,1]$,
\begin{equation}\label{eq:indvar}
\Varind_w(W_k)=\gamma\,w\,k+O(1),\qquad \Varind_w(N_k)=\tfrac13c^2\gamma\,w\,k^3+O(k^2).
\end{equation}
\end{enumerate}
\end{proposition}

By \eqref{eq:pivalues}, $\gamma\approx0.12413$ and $\frac13c^2\gamma\approx0.00140$.

\begin{proof}
(1) By \eqref{eq:piq}, $\int_{(2/3,1]}\frac1w\,d\pi(w)=2\pi(q)=2c$, which is the first formula. The function $\phi_1(w)=w$ satisfies
\begin{equation}\label{eq:Pid}
P\phi_1=\tfrac54\phi_1-h_0 .
\end{equation}
For $w\le2/3$ this is $\frac14\cdot\frac w2+\frac34\cdot\frac{3w}2=\frac{5w}4$. For $w>2/3$ the left side is $\frac w8+\frac1{2w}(1+u^2)$ with $u=\frac{3w}2-1$, and $\frac1{2w}(1+u^2)=\frac{9w}8-\frac32+\frac1w$. Integrating \eqref{eq:Pid} with respect to $\pi$ gives $\gamma=\frac14\int w\,d\pi(w)$. Since $h_0\ge0$ and $h_0(1)=\frac12$, we have $\gamma\ge\frac12\pi(\{1\})=\frac c2$.

(2) In both parts we condition on the first step. The two children of a split evolve independently, and their total widths have the means $1$ and $u=\frac{3w}2-1$. Hence the functions $e_k(w)=\Eind_w[W_k^2]$ satisfy
\[
e_{k+1}(w)=(\cB^*e_k)(w)+\one_{(2/3,1]}(w)\,u .
\]
A direct computation gives $(\cB^*\phi_1^2)(w)+\one_{(2/3,1]}(w)\,u=\frac54w^2$ for all $w\in(0,1]$. So the functions $v_k(w)=\Varind_w(W_k)=e_k(w)-w^2$ satisfy $v_{k+1}=\cB^*v_k+\frac14\phi_1^2$ and $v_0=0$. Therefore
\begin{equation}\label{eq:indW}
\Varind_w(W_k)=\frac14\sum_{j=0}^{k-1}\bigl((\cB^*)^j\phi_1^2\bigr)(w)=\frac w4\sum_{j=0}^{k-1}(P^j\phi_1)(w).
\end{equation}
By \eqref{eq:gap} the last sum is $k\int w\,d\pi+O(w^{-\alpha})$, and the first formula in \eqref{eq:indvar} follows from (1).

Now let $m_k(w)=\Eind_w[N_k]$ and $M_k(w)=\Eind_w[N_k^2]$. Conditioning on the first step gives
\[
M_{k+1}=\cB^*M_k+s_k,\qquad s_k(w)=\one_{(2/3,1]}(w)\,m_k(1)\,m_k(u),\qquad u=\tfrac{3w}2-1,
\]
and $M_0=\one$. Hence
\[
M_k=m_k+\sum_{j=0}^{k-1}(\cB^*)^{k-1-j}s_j .
\]
By \eqref{eq:growthw}, $m_j(w)=cwj+O(1)$ uniformly in $w$. Since $u=wh_0(w)$ for $w>2/3$, we get
\[
s_j(w)=c^2j^2\,wh_0(w)+O(j+1)\,\one_{(2/3,1]}(w).
\]
The operator $\cB^*$ is positive and fixes $\phi_1$, and $\one_{(2/3,1]}\le\frac32\phi_1$. So the error terms contribute $O(k^2)$ to $M_k$. For the main terms, \eqref{eq:gap} gives $(\cB^*)^i(wh_0)=wP^ih_0=w\gamma+O(w^{1-\alpha}r^i)$. Summation over $j$ gives $M_k(w)=\frac13c^2\gamma wk^3+O(k^2)$. Since $m_k(w)^2=O(k^2)$, this proves the second formula.
\end{proof}

In particular the ratio of the standard deviation of $N_k$ to its mean is of the order $\sqrt k$ in the independent model. For the map $U$ it grows exponentially, as we will see.

\subsection{The increments of the second moment}

We return to the map $U$. For a piece $I=[m,m+w)$ put $\epsilon(I)=1$ if $m$ is odd and $\epsilon(I)=-1$ if $m$ is even.

\begin{proposition}\label{prop:pairs}
For all $k\ge0$,
\begin{equation}\label{eq:pairs}
\E[W_{k+1}^2]-\E[W_k^2]=\frac14\,\E\Bigl[\sum_{I\in\cI_k}|I|^2\Bigr]+\frac14\,\E\Bigl[\sum_{I\ne J}\epsilon(I)\epsilon(J)\,|I|\,|J|\Bigr],
\end{equation}
where the second sum runs over the ordered pairs of different elements of the multiset $\cI_k$. The first term on the right is equal to $\Varind_1(W_{k+1})-\Varind_1(W_k)$. Moreover $\E[W_k^2]\le(5/4)^k$.
\end{proposition}

\begin{proof}
The children of a piece $I$ have the total width $\frac12|I|$ if $\epsilon(I)=-1$ and $\frac32|I|$ if $\epsilon(I)=1$. So
\[
W_{k+1}-W_k=\tfrac12Z_k,\qquad Z_k=\sum_{I\in\cI_k}\epsilon(I)|I| .
\]
By Lemma~\ref{lem:cong}, the pieces of generation $k$ of $n$ and of $n+2^k$ have the same histories and the same widths, and their left endpoints differ by powers of $3$, which are odd. Hence $W_k(n+2^k)=W_k(n)$ and $Z_k(n+2^k)=-Z_k(n)$, so $\E[W_kZ_k]=0$. It follows that $\E[W_{k+1}^2]=\E[W_k^2]+\frac14\E[Z_k^2]$, which is \eqref{eq:pairs}. By \eqref{eq:Aphi} the first term on the right is $\frac14((\cB^*)^k\phi_1^2)(1)$, and this is the increment in \eqref{eq:indW} for $w=1$. Since $|Z_k|\le W_k$, we also get $\E[W_{k+1}^2]\le\frac54\E[W_k^2]$.
\end{proof}

So the difference between $U$ and the independent model lies in the pairs $I\ne J$. The two children of a split have opposite signs, and at the next step they contribute a negative term. On the other hand, two pieces with the same left endpoint have equal signs and contribute a positive term, and this persists: at every later step each of them has a descendant with the same left endpoint as a descendant of the other. We now show that this happens often enough to make the second moments grow exponentially.

\subsection{Coalescence}

We call two histories $\omega,\omega'\in\Omega_k$ \emph{coalesced}, and write $\omega\sim\omega'$, if $o(\omega)=o(\omega')$ and $C_\omega=C_{\omega'}$. Then $r_\omega=r_{\omega'}$, and by \eqref{eq:affine} the pieces with these histories have the same left endpoint for every $n$ in this class. If $\omega\not\sim\omega'$, then the left endpoints agree for at most one $n$. Coalescence arises quickly after a split. If the two children have the left endpoints $8t+4$ and $8t+5$, then three steps later each of them has a descendant with the left endpoint $3t+2$. If their left endpoints are $32t+2$ and $32t+3$, the same happens after four steps with the left endpoint $18t+2$. Garner \cite{Gar85} studied the coalescence of the trajectories of consecutive integers. For congruence classes of coalescing trajectories see Frinkle \cite{Fri26}. Millner \cite{Mil26} constructs arbitrarily large sets of integers whose trajectories meet at the same step and with the same number of odd steps.

For $k\ge0$ let $\mathcal A_k$ be the set of pairs $(\omega,\omega')\in\Omega_k\times\Omega_k$ with $\omega\sim\omega'$ and $w_k(\omega)=w_k(\omega')=1$, and let
\[
A_k=2^{-k}\,\#\mathcal A_k .
\]
This is the block average of the number of ordered pairs of pieces of width $1$ in generation $k$ whose histories are coalesced. The pairs with $\omega=\omega'$ are included, so $A_k\ge\E[\Full_k]$.

\begin{maintheorem}[Exponential growth of the second moments]\label{thm:C}
The limit $\lambda_*=\lim_{k\to\infty}A_k^{1/k}$ exists, and $1<\lambda_*\le\frac54$. For all $k\ge1$ we have
\begin{equation}\label{eq:Cbounds}
\E[W_k^2]\ge A_k,\qquad \E[N_k^2]\ge A_k,
\end{equation}
and $\E[W_k^2]\le(5/4)^k$, $\E[N_k^2]=O((5/4)^k)$. In particular, the variances of $W_k$ and $N_k$ over a block of length $2^k$ grow exponentially in $k$.
\end{maintheorem}

\begin{proof}
\emph{Bounds by $A_k$.} We have $A_k\le\E[\Full_k^2]$, $\Full_k\le N_k$ and $\Full_k\le W_k$. This gives \eqref{eq:Cbounds}. The upper bound for $\E[W_k^2]$ is part of Proposition~\ref{prop:pairs}. By Proposition~\ref{prop:split} we have $N_k\le1+\sum_{j\le k}W_j$, so the triangle inequality for the norm $\E[X^2]^{1/2}$ gives $\E[N_k^2]^{1/2}\le1+\sum_{j\le k}(5/4)^{j/2}=O((5/4)^{k/2})$. Since $\E[W_k]=1$ and $\E[N_k]=O(k)$, the last statement of the theorem follows from \eqref{eq:Cbounds} once we know that $\lambda_*>1$.

\emph{Concatenation.} Let $\zeta\in\Omega_j$ with $w_j(\zeta)=1$ and $\eta\in\Omega_i$. Then the concatenated word $\zeta\eta$ belongs to $\Omega_{j+i}$, its widths after step $j$ are those of $\eta$, and composing the affine maps in \eqref{eq:affine} we get
\begin{equation}\label{eq:concat}
o(\zeta\eta)=o(\zeta)+o(\eta),\qquad C_{\zeta\eta}=3^{o(\eta)}C_\zeta+2^jC_\eta .
\end{equation}
Conversely, every word in $\Omega_{j+i}$ whose width after step $j$ is $1$ has this form. Let $\zeta\sim\zeta'$ in $\Omega_j$ with $w_j(\zeta)=w_j(\zeta')=1$, and let $\eta,\eta'\in\Omega_i$. By \eqref{eq:concat},
\begin{equation}\label{eq:equiv}
\zeta\eta\sim\zeta'\eta'\quad\text{if and only if}\quad\eta\sim\eta' .
\end{equation}

\emph{A renewal equation.} Let $(\omega,\omega')\in\mathcal A_k$ with $k\ge1$. We say that this pair has a joint return at the step $j\in\{1,\dots,k\}$ if the initial segments of length $j$ of $\omega$ and $\omega'$ form a pair in $\mathcal A_j$. There is a joint return at the step $k$. Let $\Phi_j\subset\mathcal A_j$ be the set of the pairs with no joint return before the step $j$, and let $\varphi_j=2^{-j}\,\#\Phi_j$. Decomposing the pairs in $\mathcal A_k$ at their first joint return and using \eqref{eq:equiv}, we obtain
\begin{equation}\label{eq:Arenewal}
A_k=\sum_{j=1}^k\varphi_jA_{k-j}\qquad(k\ge1),\qquad A_0=1 .
\end{equation}
If $\omega\in\Omega_j$ returns to the width $1$ for the first time at the step $j$, then $(\omega,\omega)\in\Phi_j$. By \eqref{eq:pathprob} the number of these words is $2^jf_j$. So $\varphi_j\ge f_j$ for all $j$.

\emph{A pair with $\omega\ne\omega'$.} Consider the following two words of length $9$, listed with their widths.
\begin{center}
\begin{tabular}{r*{9}{c}}
\toprule
step & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
$\zeta$ & $\sym{1L}$ & $\sym0$ & $\sym0$ & $\sym1$ & $\sym1$ & $\sym1$ & $\sym{1L}$ & $\sym{1L}$ & $\sym{1L}$\\[2pt]
width & $1$ & $\frac12$ & $\frac14$ & $\frac38$ & $\frac9{16}$ & $\frac{27}{32}$ & $1$ & $1$ & $1$\\[2pt]
$\zeta'$ & $\sym{1R}$ & $\sym1$ & $\sym0$ & $\sym0$ & $\sym1$ & $\sym1$ & $\sym1$ & $\sym1$ & $\sym{1L}$\\[2pt]
width & $\frac12$ & $\frac34$ & $\frac38$ & $\frac3{16}$ & $\frac9{32}$ & $\frac{27}{64}$ & $\frac{81}{128}$ & $\frac{243}{256}$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
Both words are admissible and contain seven odd symbols, and \eqref{eq:constants} gives $C_\zeta=C_{\zeta'}=6049$. (For example, the interval $[2186,2187)$ occurs twice in $\cI_9(509)$, with these two histories.) The width of $\zeta'$ is less than $1$ before the step $9$, so there is no earlier joint return. Hence $(\zeta,\zeta')$ and $(\zeta',\zeta)$ belong to $\Phi_9$, and $\varphi_9\ge f_9+2\cdot2^{-9}$. Since $\sum_jf_j=1$ by Proposition~\ref{prop:F}, we obtain
\begin{equation}\label{eq:excess}
\sum_{j\ge1}\varphi_j\ge1+\tfrac1{256} .
\end{equation}

\emph{Growth.} By \eqref{eq:equiv}, $(\zeta,\zeta')\in\mathcal A_j$ and $(\eta,\eta')\in\mathcal A_i$ imply $(\zeta\eta,\zeta'\eta')\in\mathcal A_{j+i}$. So $A_{j+i}\ge A_jA_i$. Moreover $A_i\ge2^{-i}>0$, because the word $\sym{1L}\cdots\sym{1L}$ belongs to $\Omega_i$ and has the final width $1$. By Fekete's lemma the limit $\lambda_*$ exists and equals $\sup_{k\ge1}A_k^{1/k}$. It is at most $5/4$ by \eqref{eq:Cbounds} and Proposition~\ref{prop:pairs}. Suppose that
\begin{equation}\label{eq:criterion}
x>0\quad\text{and}\quad\sum_{j=1}^J\varphi_jx^{-j}\ge1\quad\text{for some }J\ge1 ,
\end{equation}
and let $a=\min_{0\le i<J}A_ix^{-i}>0$. By \eqref{eq:Arenewal} and induction on $k$, $A_k\ge ax^k$ for all $k\ge0$: this holds for $k<J$ by the choice of $a$, and for $k\ge J$ we have
\[
A_k\ge\sum_{j=1}^J\varphi_jA_{k-j}\ge ax^k\sum_{j=1}^J\varphi_jx^{-j}\ge ax^k .
\]
So \eqref{eq:criterion} implies $\lambda_*\ge x$. By \eqref{eq:excess} there is a $J$ with $\sum_{j\le J}\varphi_j>1$, and then \eqref{eq:criterion} holds for some $x>1$. This proves $\lambda_*>1$.
\end{proof}

The criterion \eqref{eq:criterion} gives explicit lower bounds. We computed $A_k$ for $k\le32$ by enumeration and obtained $\varphi_1,\dots,\varphi_{32}$ from \eqref{eq:Arenewal}. The first eight of these numbers are equal to $f_1,\dots,f_8$, and $\varphi_9=f_9+\frac3{256}$. Together with $\varphi_j\ge f_j$ for $33\le j\le56$ this verifies \eqref{eq:criterion} for $x=1.029$, in exact rational arithmetic. Hence
\begin{equation}\label{eq:lambdabound}
\lambda_*\ge1.029 .
\end{equation}

\subsection{Computations}\label{sec:comp}

Table~\ref{tab:second} and Figure~\ref{fig:variance} compare $U$ with the independent model. The table also contains the median and the 99th percentile of $N_k$ over a block, and the mean of the number $D_k(n)$ of classes of coalesced histories among the pieces in $\cI_k(n)$. This number depends only on $n$ modulo $2^k$. For given $k$ and all but finitely many $n$ it is the number of different left endpoints in generation $k$.

\begin{table}[t]
\centering\small
\caption{The number of pieces $N_k$, the number $D_k$ of classes of coalesced histories, and the total width $W_k$ over a block of length $2^k$. The columns ``ind.'' refer to the independent model started from width $1$. The entries for $k\le32$ are exact up to rounding; those with margins, and the median, the percentile and $\E[D_k]$ for $k\ge40$, are estimates.}\label{tab:second}
\begin{tabular}{rrrrrrrrrr}
\toprule
 & & & & & \multicolumn{3}{c}{$\Var(N_k)$} & \multicolumn{2}{c}{$\Var(W_k)$}\\
\cmidrule(lr){6-8}\cmidrule(lr){9-10}
$k$ & $\E[N_k]$ & med. & 99\% & $\E[D_k]$ & $U$ & ind. & ratio & $U$ & ind.\\
\midrule
3 & 2.125 & 2 & 4 & 2.125 & 1.109 & 1.297 & 0.855 & 0.453 & 0.609\\
6 & 2.922 & 2 & 9 & 2.531 & 4.197 & 4.608 & 0.911 & 0.836 & 1.084\\
10 & 3.780 & 3 & 14 & 2.833 & 10.61 & 11.71 & 0.907 & 1.357 & 1.654\\
12 & 4.205 & 3 & 17 & 2.979 & 14.88 & 16.39 & 0.908 & 1.658 & 1.928\\
16 & 5.008 & 3 & 23 & 3.207 & 26.60 & 28.85 & 0.922 & 2.327 & 2.463\\
20 & 5.798 & 3 & 30 & 3.397 & 43.27 & 45.56 & 0.950 & 3.113 & 2.985\\
25 & 6.765 & 3 & 40 & 3.582 & 73.24 & 73.40 & 0.998 & 4.288 & 3.628\\
26 & 6.957 & 3 & 42 & 3.614 & 80.68 & 79.98 & 1.009 & 4.552 & 3.756\\
30 & 7.711 & 3 & 51 & 3.720 & 116.0 & 109.8 & 1.056 & 5.716 & 4.265\\
32 & 8.087 & 3 & 56 & 3.767 & 137.5 & 127.0 & 1.082 & 6.371 & 4.518\\
\midrule
40 & 9.585 & 3 & 76 & 3.91 & $252.5\pm2.0$ & 212.5 & 1.19 & $9.60\pm0.06$ & 5.525\\
60 & 13.293 & 3 & 139 & 4.05 & $915\pm9$ & 566.1 & 1.62 & $23.7\pm0.2$ & 8.023\\
80 & 16.980 & 4 & 211 & 4.01 & $2604\pm35$ & 1173 & 2.22 & $54.6\pm0.6$ & 10.511\\
100 & 20.662 & 4 & 289 & 3.89 & $6627\pm109$ & 2101 & 3.2 & $121.8\pm1.9$ & 12.996\\
120 & 24.342 & 4 & 364 & 3.73 & $15751\pm248$ & 3415 & 4.6 & $274.5\pm4.6$ & 15.479\\
140 & 28.021 & 4 & 430 & 3.56 & $37468\pm662$ & 5185 & 7.2 & $600\pm10$ & 17.962\\
\bottomrule
\end{tabular}
\end{table}

For $k\le32$ we enumerated all residue classes modulo $2^k$. For $k\ge40$ the averages $\E[N_k]$ were computed from \eqref{eq:renewal} and the values for the independent model by similar recursions; the other entries are estimates. The median, the percentile and the mean of $D_k$ come from $2\cdot10^6$ random residue classes modulo $2^{140}$, and the estimates of $\E[D_k]$ have margins of $\pm0.01$. Such a sample is not suited to the variances, which depend strongly on rare classes with unusually many odd steps. For the variances we used a splitting method. The binary digits of $n$ are chosen one after another, and at each step a residue class is copied or discarded at random, with probabilities that depend on its current values of $N_j$ and $W_j$ and keep the estimator unbiased. The margins in Table~\ref{tab:second} are $1.96$ standard errors, computed from independent batches. For $k=32$ the method gives $137.5\pm0.7$ for $\Var(N_{32})$ and $6.39\pm0.03$ for $\Var(W_{32})$, in agreement with the exact values $137.47$ and $6.371$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{variance.pdf}
\caption{Left: the variance of $N_k$ over a block for the map $U$ and for the independent model, on a logarithmic scale. The curve for $U$ is exact for $k\le32$; the points are the estimates of Table~\ref{tab:second}, whose margins are smaller than the markers. Right: the contributions of the single pieces, of the coalesced pairs and of all other pairs $I\ne J$ to $\E[W_{k+1}^2]-\E[W_k^2]$ in \eqref{eq:pairs}, for $1\le k\le32$.}\label{fig:variance}
\end{figure}

The variance of $N_k$ is equal to that of the independent model for $k\le2$. It is smaller for $3\le k\le25$, and it is larger for $26\le k\le32$ and at all larger values of $k$ in the table. The variance of $W_k$ is smaller than in the independent model for $2\le k\le18$ and larger from $k=19$ on. For $W_k$ the reason can be read off from \eqref{eq:pairs}. The contribution of the single pieces is the same in both cases. The coalesced pairs with $I\ne J$ contribute nothing for $k\le3$, and a positive amount that increases with $k$ for $4\le k\le32$. The other pairs contribute a negative amount for all $k\le32$. From $k=9$ on, the first amount is the larger one in absolute value.

Between $k=60$ and $k=140$ the estimates of $\E[W_k^2]$ grow by a factor of about $1.041$ per step, and those of $\E[N_k^2]$ by a factor of about $1.045$. This suggests that $\lambda_*$ is about $1.04$.

The table also shows how far $N_k$ is from being concentrated near its mean: for $k=140$ the mean is $28.0$, but the median is $4$. In our sample, the proportion of the residue classes for which generation $k$ contains a piece of width $1$ is $0.152$ for $k=10$, $0.046$ for $k=60$ and $0.010$ for $k=140$, whereas the mean number of such pieces stays close to $c\approx0.184$. By Proposition~\ref{prop:split} the linear growth of $\E[N_k]$ is therefore due to a small and decreasing proportion of the integers in a block.

\subsection{Open problems}

\begin{enumerate}
\item Determine $\lambda_*$. Do $\Var(N_k)^{1/k}$ and $\Var(W_k)^{1/k}$ converge to $\lambda_*$?
\item Is the mean $\E[D_k]$ of the number of different left endpoints bounded, and does it converge as $k\to\infty$? In Table~\ref{tab:second} it increases to about $4.05$ near $k=60$ and then decreases to $3.56$ at $k=140$.
\item Is there a closed form for $c=\pi(\{1\})$? Does the equation $F(1/\lambda)=1$ have solutions $\lambda\ne1$ with $|\lambda|>\rho(\alpha_*)$?
\item The splitting procedure makes sense for $2$-adic integers $n$, since it uses only the parity of the left endpoints. Is the sequence $(N_k(n))_{k\ge0}$ bounded for almost every $n\in\ZZ_2$ with respect to Haar measure? By the Borel--Cantelli lemma it would suffice that the proportions of the residue classes with $\Full_k\ge1$ have a finite sum over $k$.
\item On the integers $U$ coincides with $T$, so Konstadinidis's conjecture that every orbit of $U$ approaches $\{1,2\}$ is at least as strong as the $3x+1$ conjecture. Is there an analogue for $U$ and Lebesgue-almost every $x$ of the theorems of Tao \cite{Tao22} and Inselmann \cite{Ins24}?
\end{enumerate}

\section{Formalization, computations and the use of AI tools}\label{sec:lean}

\subsection*{Formalization}
Proposition~\ref{prop:split}, Theorem~\ref{thm:A} and the analytic part of Theorem~\ref{thm:B} have been formalized in Lean~4 with Mathlib. The formalization starts from the splitting rule \eqref{eq:children}. It contains Proposition~\ref{prop:split}; both parts of Theorem~\ref{thm:A}, for real-valued test functions; the kernel $P$, the drift condition \eqref{eq:drift}, the minorization at the atom and a proof of the contraction theorem of \cite{HM11} in this setting; the estimate \eqref{eq:gap}, where $\pi(g)$ is defined as the limit of $(P^kg)(1)$; the two relations \eqref{eq:jordan}; and the asymptotic formulas \eqref{eq:growth} for both block averages. A second file contains Proposition~\ref{prop:cycles}. The files contain no \texttt{sorry}, use only the standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), and were checked with Lean 4.37.1 and Mathlib v4.37.1. They are contained in the ancillary files, in the folder \texttt{anc/lean}, and are also available at \url{https://github.com/OmidAmiriE/width-branching-operator-lean}.

The following is not formalized: the relation between the pieces and the map $U$; Lemma~\ref{lem:cong}, which is replaced by an induction using shifts by $2^k$; the space $X_\alpha$ and all statements about spectra, including Proposition~\ref{prop:sup}; the invariant measure $\pi$ as a measure and its uniqueness; and Sections~\ref{sec:renewal} to \ref{sec:second}, except for Proposition~\ref{prop:cycles}.

\subsection*{Computations}
The programs and their output are contained in the ancillary files.
\begin{itemize}
\item \texttt{exact\_blocks.py}: enumeration of the residue classes modulo $2^k$ for $k\le32$ (Tables~\ref{tab:first} and \ref{tab:second}, Figure~\ref{fig:variance}, the numbers $A_k$).
\item \texttt{first\_return.py}: the numbers $f_k$ and the constants in Section~\ref{sec:numc}.
\item \texttt{zeros.py}: the winding number in Section~\ref{sec:ess}.
\item \texttt{independent\_model.py}: the independent model.
\item \texttt{plain\_sampling.py} and \texttt{splitting\_estimate.py}: the estimates in Table~\ref{tab:second}.
\item \texttt{growth\_rate.py}: the bound \eqref{eq:lambdabound}.
\item \texttt{cycles\_minus\_one.py}: the periodic orbits of $U_{-1}$ in Section~\ref{sec:plateau}.
\item \texttt{checks.py}: the values of $N_k(n)$ and $\kappa(n)$ quoted in the text, and tests of Theorem~\ref{thm:A}, Lemma~\ref{lem:cong}, Theorem~\ref{thm:plateau} and the examples of coalescence.
\item \texttt{make\_figure.py}: Figure~\ref{fig:variance}.
\end{itemize}

\subsection*{Use of AI tools}
The author proposed the subject and directed the work, which grew out of a longer exploration of the $3x+1$ map. Claude (Anthropic) was used extensively at every stage: for the exploration, the first draft, the programs and computations, the Lean files, and the revision of the text. It also found and proved Propositions~\ref{prop:sup}, \ref{prop:ess} and \ref{prop:pairs}, Lemma~\ref{lem:tail} and Theorem~\ref{thm:C}. The exploration, the first draft and the original Lean files were done mainly with Claude Opus~5.5; the revision, including the final programs and the results just listed, was done with Claude Opus~5.6. Claude and Gemini (Google) were also used to review the paper, and the identity in Proposition~\ref{prop:ind}(1) comes from one of these reviews. The author is responsible for the content.

\end{document}